\documentclass[11pt]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage[left=1in,right=1in,top=.87in,bottom=.91in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor,graphicx}
\usepackage[section]{placeins}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{linktone}{HTML}{175856}
\hypersetup{linkcolor=linktone,citecolor=linktone,urlcolor=linktone}
\pdftrailerid{}
\hypersetup{pdftitle={From a dark momentum band to low-energy local fluctuations},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\av}{\mathop{\mathrm{av}}\nolimits}
\newcommand{\ad}{\mathop{\rm ad}\nolimits}
\newcommand{\Var}{\mathop{\rm Var}\nolimits}
\newcommand{\ee}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf 1}
\title{From a dark momentum band to low-energy local fluctuations}
\author{Mark Gladden - Astra 6.2\\[-1pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Suppose the connected static structure factor of a finite quantum spin system is small on average over a fixed open momentum band. How much energy can an on-site probe need to excite the ground state? For bounded finite-range interactions we bound the site-averaged first energy moment in terms of the band average, uniformly in system size and without translation invariance. If the average on-site variance stays positive and bounded away from zero, at least half the local inelastic weight must move to low energies as the band darkens. The symmetrized energy-weighted structure factor has Fourier support set by the interaction range, whereas static correlations can extend across the sample. A weighted Bell-polynomial count improves the logarithmic correction in one dimension. We construct a finite-range chain with nonvanishing variance at every site that rules out a universal linear first-moment bound. Its rare high-energy fluctuations do not rule out a linear median bound. In a solvable coherent Ising chain, with heat-bath rate set to one, the median equals the square of the mean.
\end{abstract}

\section{What can missing static weight tell us?}
A row of independent singlet dimers has a static spin structure factor proportional to $1-\cos q$. The forward direction is completely dark, yet the chain is gapped. The relevant distinction is between a zero at a point and small weight throughout a \emph{fixed band}. Suppose the interactions have bounded range and strength, and that a site probe generally fluctuates in the ground state. Can its connected static signal become small on average in such a band while nearly all the local fluctuation weight remains expensive to excite?

Theorem~\ref{th:main} answers this question without translation invariance, an exact conservation law or an assumed dispersion. A static band average controls an energy moment integrated over \emph{all} momenta. It thereby constrains the actual spectral measure produced by applying a local operator, not just the energy of the lowest state in an unrelated sector. The proof first transfers the static bound to the first energy moment on that band using bounds on the higher odd moments. The symmetrized first moment is a nonnegative trigonometric polynomial whose degree is independent of the sample size. For the static structure factor this degree can grow with the sample. Positivity then lets the integral on that band bound the integral over the whole torus.

Section~\ref{sec:bell} exploits the two ends of an interval to improve the one-dimensional estimate. Sections~\ref{sec:ising} and~\ref{sec:east} distinguish two questions not separated by an ordinary gap bound. A rare, hard component can prevent the \emph{first moment} from being bounded linearly by the band average. It need not do the same to the energy below which half the local weight is found. We give the full bounded-spin construction and compute both quantities for the soft component.

\paragraph{Precedents.}
Positive frequency moments and their relation to gaps and static density scattering are well established, notably in the long-wavelength quantum-weight setting of Onishi and Fu~\cite{of}. Other correlation-based excitation bounds use spectral positivity and equations of motion~\cite{nx}. Strict stealth on a momentum set has implications for rigidity in point processes~\cite{gl}, and hyperuniform spin-chain ground states occur for long-range interactions~\cite{bt}. Here the observable is an arbitrary bounded on-site Hermitian field, the observed set need not meet the origin, and the conclusion concerns a sector of nonvanishing measured weight. We use finite-range commutator growth and local energy-tail estimates in the tradition of Refs.~\cite{akl,adrh,ad}. In particular the one-dimensional Bell counting is not itself new. We need it with an extra spatial sum for an extensive Fourier probe. Our examples also use established stochastic-matrix and facilitated-spin dynamics~\cite{smf,wild,glauber,god,pancotti}.

\section{A finite-volume band certificate}\label{sec:band}
Let $\Lambda\subset\Z^d$ be finite with $N=|\Lambda|$. The Hilbert space is a finite-dimensional tensor product over its sites. Consider open boundary conditions and Hermitian interactions
\begin{equation}
 H=\sum_X h_X,\qquad |X|\le s,\quad\operatorname{diam}(X)\le R,\quad
 \sup_{x\in\Lambda}\sum_{X\ni x}\norm{h_X}\le J .\label{eq:local}
\end{equation}
Diameter is measured in a fixed lattice metric with finite balls. Scalar energy shifts do not enter any bound. Initially assume a unique normalized ground state $\ket0$ of energy $E_0$ and write $K=H-E_0$. At each site choose a Hermitian $n_x$ with $\norm{n_x}\le n_0$. Set $\delta n_x=n_x-\br{n_x}$, with all expectations in $\ket0$. With $\T^d=(-\pi,\pi]^d$, define
\begin{align}
 A_q&=\sum_{x\in\Lambda} e^{iq\cdot x}\delta n_x,\qquad
 S(q)=N^{-1}\br{A_q^\dagger A_q},\nonumber\\
 \ee&=\av_{q\in U} S(q),\qquad
 v=N^{-1}\sum_x\br{(\delta n_x)^2}=\av_{\T^d}S .
 \label{eq:setup}
\end{align}
Every average is the integral divided by the volume of its \emph{own} domain. The nonempty open $U\subset\T^d$ is fixed throughout any volume or parameter limit. It need not be symmetric. Open samples have a continuous structure factor as defined in \eqref{eq:setup}; the proof does not interpolate finite-torus momentum data.

Let $\mathcal D$ be a fixed finite symmetric subset of $\Z^d$ containing zero and all differences $x-y$ that may occur inside a single interaction support. For example, take the full lattice ball of possible displacements up to range $R$. Write
\begin{equation}
 \kappa=\inf_{p\ge0}
 \left\{\av_U p:\ \operatorname{supp}\widehat p\subset\mathcal D,\ 
                    \av_{\T^d} p=1\right\}.
 \label{eq:kappa}
\end{equation}
The infimum is over real trigonometric polynomials; $\kappa>0$ is proved below. In particular it is independent of $N$. We measure local excitation energies by
\begin{equation}
 \nu(B)=\frac1N\sum_x\br{\delta n_x\ind_B(K)\delta n_x},\qquad
 F=\int_0^\infty\omega\,\nu(\mathrm{d}\omega)=\frac1N\sum_x\br{\delta n_x K\delta n_x}.
 \label{eq:nu}
\end{equation}
The unnormalized measure has mass $v$ and no atom at zero for a unique ground state. For $v>0$ its mean energy is $F/v$, not $F$. Its lower median is $E_{1/2}=\inf\{E:\nu([0,E])\ge v/2\}$.

\begin{theorem}[A fixed dark band bounds the local spectrum]\label{th:main}
For positive odd integers $p$, define
\[
 C_p=n_0^2(2J)^p\prod_{j=1}^p[1+j(s-1)].
\]
Then $F\le B(\ee)$ for all $\ee\ge0$, where $B(0)=0$ and, for $\ee>0$,
\begin{align}
 B(\ee)&:=\kappa^{-1}
 \inf_{\substack{p\ge1\\p\ {\rm odd}}} C_p^{1/p}\ee^{1-1/p}
 \nonumber\\[-1pt]
 &\le \frac{4esJ}{\kappa}\,\ee\,[1+\log_+(n_0^2/\ee)] .
 \label{eq:general}
\end{align}
Here $\log_+ t=\max(0,\log t)$. If $v>0$, then $E_{1/2}\le 2B(\ee)/v$, equivalently $\nu([0,2B(\ee)/v])\ge v/2$. Some nonzero normalized on-site trial vector $\delta n_x\ket0/\norm{\delta n_x\ket0}$ has mean excitation energy at most $B(\ee)/v$, and the excitation gap $\Delta$ satisfies $\Delta v\le B(\ee)$.
\end{theorem}

\subsection{The positive polynomial that sees the band}
Define a positive measure $\mu_q$ by averaging the spectral measures of $A_q\ket0$ and $A_q^\dagger\ket0$, each with weight $1/(2N)$. Its moments are
\begin{equation}
 m_p(q)=\frac1{2N}\left(\br{A_q^\dagger K^p A_q}+\br{A_q K^p A_q^\dagger}\right).
 \label{eq:odd}
\end{equation}
On-site Hermitian probes at distinct sites commute, so $A_q$ is normal. In particular $m_0(q)=S(q)=S(-q)$. For odd $p$,
\begin{equation}
 m_p(q)=\frac1{2N}\br{[A_q^\dagger,\ad_H^p(A_q)]}.
 \label{eq:comm}
\end{equation}
Indeed, in an eigenbasis, $(\ad_H^p A)_{ab}=(E_a-E_b)^p A_{ab}$. The second ordering in the commutator contributes the reversed spectral moment with multiplier $-(-1)^p$. The two unsymmetrized positive-frequency measures can differ even though their total masses agree. No inversion or time-reversal symmetry is being assumed.

Putting $f=m_1$ gives
\[
 f(q)=\frac1{2N}\sum_{x,y,X}e^{iq\cdot(y-x)}\br{[n_x,[h_X,n_y]]}.
\]
The inner commutator requires $y\in X$ and the outer one $x\in X$. Positivity follows from \eqref{eq:odd}, not from individual terms in the sum. Thus $f$ is in the finite Fourier space of \eqref{eq:kappa}, and $\av_{\T^d} f=F$ by orthogonality. If a nonnegative trigonometric polynomial has mean one, each Fourier coefficient has absolute value at most one. The feasible set in \eqref{eq:kappa} is therefore compact. If its minimum were zero, the minimizer would vanish on $U$ by continuity and nonnegativity. By uniqueness for trigonometric polynomials (or successive one-variable analytic continuation on a box in $U$), it would vanish everywhere. This contradicts its normalization. Consequently
\begin{equation}
 \kappa F\le\av_U f . \label{eq:transfer}
\end{equation}
For an interval range $R$ on the integer line the full-degree norming constant is computable. By Fej\'er--Riesz factorization each nonnegative polynomial of degree at most $R$ is the squared modulus of $\sum_{j=0}^R a_j e^{ijq}$. Its full mean is $\sum_j|a_j|^2$. Its band mean gives the Gram form, so a valid constant is the smallest eigenvalue of $G_{j\ell}=\av_U e^{i(j-\ell)q}$, $0\le j,\ell\le R$. Complex conjugating the coefficients if necessary gives the same minimum. A smaller displacement set may permit a better constant. In practice a narrow band at large $R$ can give very poor conditioning.

\subsection{The outer-site count and the local spectral conclusion}\label{sec:count}
Expand $\ad_H^p(n_y)$ into ordered words in the $h_X$. Each surviving next support meets the preceding union. After $j$ factors this union has at most $g_j=1+j(s-1)$ sites, $g_0=1$. For each fixed prefix, the sum of norms of the possible next interactions is at most $Jg_j$ by \eqref{eq:local}. With $\norm{[A,B]}\le2\norm A\norm B$, the sum of the norms of the inner words is bounded by $n_0(2J)^p\prod_{j=0}^{p-1}g_j$. For each word there are at most $g_p$ possible sites $x$ for the outer $[n_x,\cdot]$, each costing at most $2n_0$ times the word norm. The sum over $y$ and the factor $1/(2N)$ in \eqref{eq:comm} leave precisely $C_p$. This final spatial count is why one does not lose a factor proportional to the volume. In particular
\[
 0\le m_p(q)\le C_p\le n_0^2(2sJ)^p p! ,
\]
since $g_j\le js$ for $j\ge1$.

For odd $p>1$, H\"older's inequality for $\mu_q$ gives
$f(q)\le m_p(q)^{1/p}m_0(q)^{1-1/p}$. The $p=1$ bound is direct. Averaging on $U$, concavity of $t^{1-1/p}$ and \eqref{eq:transfer} give the first line of \eqref{eq:general}. When $\ee=0$, use $p=3$. When $\ee>0$, put $L=\log_+(n_0^2/\ee)$ and take the smallest positive odd $p\ge\max(1,L)$. Then $p\le2(1+L)$ and $(n_0^2/\ee)^{1/p}\le e$. As $(p!)^{1/p}\le p$, this proves the second line.

For $v>0$, Markov's inequality for $\nu$ at $2F/v$ gives the asserted half-mass statement; for $F=0$ all mass is at zero. The average $F/v$ is the convex combination of local Rayleigh quotients with weights $\br{(\delta n_x)^2}/(Nv)$. At least one quotient is no larger. Each nonzero trial vector is orthogonal to the unique ground state, hence $F\ge\Delta v$. Only when the Hamiltonian, state \emph{and probes} give equivalent sites do all local quotients coincide. The theorem proves neither extensive degeneracy of low modes nor softness at each site.

\paragraph{Ground multiplets and failed shortcuts.}
For a normalized pure ground vector in a degenerate multiplet let $P_0$ be the spectral projection of $K$ at zero. For the inelastic experiment, replace both Fourier vectors defining $\mu_q$ by their $(1-P_0)$ projections, define the measured zeroth moment by their \emph{symmetrized} inelastic mass, and use $\nu_{\rm exc}(B)=\nu(B\setminus\{0\})$. Higher moments and \eqref{eq:comm} do not change. With $\ee_{\rm exc}=\av_U \mu_q^{\rm exc}([0,\infty))$ and $v_{\rm exc}=\nu_{\rm exc}([0,\infty))$, the same proof gives $F\le B(\ee_{\rm exc})$. When $v_{\rm exc}>0$ the median and trial-vector conclusions apply to the projected measure and vectors, and the gap is measured above $P_0$. A connected measurement without that projection can still include elastic weight; one cannot use its variance in place of $v_{\rm exc}$. In a unique finite-volume ground state a near-degenerate partner is counted. The theorem says nothing about a bulk gap defined by first discarding it. A product eigenstate of every probe has $v=0$ and can be dark at all momenta with a positive gap.

For the singlet dimers take $n_x=Z_x$ and $X\otimes X+Y\otimes Y+Z\otimes Z$ on each pair. The local variance is one, the pair gap is four, and $S(q)=1-\cos q$ because only the two sites of a dimer have a nonzero off-diagonal covariance. On $U=(-a,a)$, $0<a<\pi$, both $\ee$ and the degree-one $\kappa$ equal $1-\sin(a)/a$. Shrinking $U$ changes the conditioning, not the energy of the excitation. Figure~\ref{fig:dimer} displays both quantities entering the band average.
\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/dimer-band.pdf}
\caption{A dark point is not a fixed dark band. For singlet dimers the exact structure factor $S(q)=1-\cos q$ has a zero at $q=0$ (panel A). The shaded interval has half-width $a=\pi/3$; the dot in panel B gives its average. More generally $\ee=1-\sin(a)/a$ also equals the degree-one norming constant for this band. Taking $a$ small makes this average small without changing the pair gap of four.}\label{fig:dimer}
\end{figure}

\section{A sharper estimate on the line}\label{sec:bell}
In one dimension, histories of a nested commutator can create a new interaction label only at an endpoint of the current set of distinct labels. The usual local-operator count~\cite{ad} must also accommodate the final site sum in \eqref{eq:comm}. This changes the ordinary Bell weight by a factor equal to the length of the block cluster.

\begin{theorem}\label{th:bell}
Assume $\Lambda\subset\Z$ and $\max X-\min X\le R$ for every nonempty interaction support, with integer $R\ge1$. Let $\bigl\{\begin{smallmatrix}p\\j\end{smallmatrix}\bigr\}$ denote a Stirling number of the second kind. For odd $p\ge1$ put
\[
 T_p=\sum_{j=1}^p(j+1)2^j\left\{\begin{matrix}p\\j\end{matrix}\right\},
 \qquad D_p=R n_0^2(2RJ)^p T_p .
\]
Theorem~\ref{th:main} holds with $C_p$ replaced by $\min(C_p,D_p)$. In particular, with $L=\log_+(n_0^2/\ee)$ and a finite constant $c_R$ depending only on $R$,
\[
 F\le c_R\,\frac{J}{\kappa}\,\ee\left(1+\frac{L}{\log(e+L)}\right)
 \qquad(\ee>0).
\]
Here $\kappa$ is taken for the physical interaction range, not a range measured in blocks.
\end{theorem}
\begin{proof}
Partition $\Z$ into consecutive blocks of $R$ sites and assign each interaction to the label $b$ of its leftmost occupied block. Their sum $K_b$ is supported on blocks $b,b+1$ and has norm at most $RJ$, by summing the incident-norm bound over the first block. Missing sites and end blocks can only reduce these counts.

Consider a word of length $p$ in the $K_b$ acting by nested commutators starting at $n_y$. The first edge touches the block containing $y$, so there are at most two initial labels. Distinct labels subsequently form a consecutive edge interval. Each new label has at most two choices, the left or right extension. For a fixed order of the $j$ first appearances, a partition of the $p$ positions into $j$ nonempty classes specifies the word uniquely: order the classes by their least position and assign the prescribed labels in that order. Some candidate words may vanish. There are at most $2^j\bigl\{\begin{smallmatrix}p\\j\end{smallmatrix}\bigr\}$ before dropping any. Each word has norm bounded by $n_0(2RJ)^p$, and at most $(j+1)R$ physical sites support its outer commutator. Multiplying by $2n_0$, summing over $y$, and dividing by $2N$ proves $m_p(q)\le D_p$. Use this or $C_p$ at each odd order.

For the asymptotic, set $B_p(x)=\sum_j\bigl\{\begin{smallmatrix}p\\j\end{smallmatrix}\bigr\}x^j$. The identity $T_p=B_p(2)+2B_p'(2)$ and the exponential generating function of set partitions give
\[
 \sum_{p\ge0}\frac{T_pt^p}{p!}=(2e^t-1)\exp(2(e^t-1)),\qquad T_0=1.
\]
Nonnegative coefficients bound $T_p$ by $p!t^{-p}$ times the displayed function. At $t=\tfrac12\log(p+1)$ the logarithm of the function is $O(\sqrt{p+1}+\log(p+1))$. Its $p$th root is uniformly bounded for $p\ge1$. It follows that $T_p^{1/p}\le C p/\log(p+1)$ with an absolute constant. Use the same odd $p$ chosen in Section~\ref{sec:count}; both $(n_0^2/\ee)^{1/p}$ and $R^{1/p}$ are bounded by constants independent of $\ee$, and $p/\log(p+1)=O(1+L/\log(e+L))$.
\end{proof}

\section{A soft component with a known spectral law}\label{sec:ising}
Before giving a counterexample it is helpful to compute the mean and median for a chain in which all sites carry unit variance. We use the stochastic-matrix correspondence of Ref.~\cite{smf} for the one-dimensional Ising heat-bath dynamics~\cite{glauber,god}, whose quantum parent is described in Ref.~\cite{wild}. In this section the overall flip rate is set to one. In other units the identity comparing a median with the square of a mean must be rescaled.

\subsection{Open-chain static signal and local first moment}
Give an open chain of $M\ge2$ spins $s_i=\pm1$ probability $\pi(s)\propto\exp(\beta\sum_{i=1}^{M-1}s_i s_{i+1})$, with $0<r=\tanh\beta<1$. Let $\ket{\psi_r}=\sum_s\sqrt{\pi(s)}\ket s$ and let $Z_i$ have diagonal entries $s_i$. The backward generator on functions is
\[
 (\mathcal L h)(s)=\sum_i c_i(s)[h(s^i)-h(s)],\qquad
 c_i(s)=\frac{1-s_i\tanh(\beta\sum_{j\sim i}s_j)}2 ,
\]
where $s^i$ flips $s_i$. Detailed balance makes $H_{\rm I}=-D_\pi^{1/2}\mathcal L D_\pi^{-1/2}$ nonnegative and Hermitian, with $D_\pi=\operatorname{diag}\pi$. Its zero eigenvector is $\ket{\psi_r}$, unique by irreducibility at finite $\beta$. For fixed neighbors the local two-by-two term is
\[
 \begin{pmatrix}c_+ &-\sqrt{c_+c_-}\\ -\sqrt{c_+c_-}&c_- \end{pmatrix},
 \qquad c_++c_-=1 .
\]
It is an orthogonal projection. Each summand has norm one, support of at most three sites, and diameter at most two. This constructs a \emph{pure ground state} parametrized by a classical inverse temperature, not a quantum thermal state.

Under $\pi$, $s_1$ is uniform and the link variables $s_i s_{i+1}$ are independent with mean $r$. Thus $\br{Z_i}=0$, $\br{Z_i Z_j}=r^{|i-j|}$, and
\begin{align}
 S_{r,M}(q)&=1+2\operatorname{Re}\sum_{k=1}^{M-1}(1-k/M)z^k
 = S_r(q)-\frac2M\operatorname{Re}\frac{z(1-z^M)}{(1-z)^2},
 \label{eq:open}\\
 z&=re^{iq},\qquad S_r(q)=\frac{1-r^2}{1-2r\cos q+r^2}.\nonumber
\end{align}
Fix once and for all $U=\{q:a<|q|<b\}$, $0<a<b<\pi$. Endpoints are immaterial. Direct integration of the Poisson kernel gives
\begin{equation}
 \ee_r=\frac2{b-a}\!\left[
 \arctan\!\left(t\cot\frac a2\right)-
 \arctan\!\left(t\cot\frac b2\right)\right],\qquad t=\frac{1-r}{1+r}.
 \label{eq:epsr}
\end{equation}
In particular $\ee_r\asymp_{a,b}1-r$ as $r\uparrow1$. On $U$ the boundary correction in \eqref{eq:open} is at most $4/(M d_a^2)$ in absolute value, where $d_a^2=(1-r)^2+2r(1-\cos a)>0$.

Put $\gamma=2r/(1+r^2)$ and $A=(1-r^2)/(1+r^2)$. The generator closes on one-spin functions: in the bulk
$\mathcal Ls_i=-s_i+\gamma(s_{i-1}+s_{i+1})/2$, while at an end the neighbor coefficient is $r$. In the $\pi$ inner product the off-diagonal matrix elements $\br{s_j,(-\mathcal L)s_i}_\pi$ vanish for $j\ne i$, since a spin flip never changes both observables (use the reversible Dirichlet form). The diagonal is $1-\gamma r=A$ in the bulk and $1-r^2$ at an end, by the correlations above. Hence $f(q)$ is constant and its open-chain value is
\begin{equation}
 F_{r,M}=\frac{(M-2)A+2(1-r^2)}{M}.
 \label{eq:softmean}
\end{equation}

\subsection{Which energy carries half the weight?}
Take the infinite-chain limit at fixed $r<1$. The local $Z$ measure is the pushforward of $S_r(q)\dd q/(2\pi)$ by $\lambda(q)=1-\gamma\cos q$. One way to see this directly is to Fourier transform the closed bulk generator on the span of the spins, with covariance inner product of kernel $r^{|i-j|}$. A single-site vector has transform of modulus one, the inner product density is $S_r$, and $-\mathcal L$ is multiplication by $\lambda$. The result is also the equilibrium correlation formula of Godr\`eche and Luck~\cite[Eq.~(4.10)]{god}. For the open-chain site average, convergence of each fixed moment follows because a finite power of the one-spin generator encounters an end for only a vanishing fraction of sites; the one-spin matrices for $-\mathcal L$ have diagonal one and off-diagonal absolute row sums at most one (or use the transpose). Their spectra lie in $[0,2]$, so polynomial approximation identifies the limiting measure.

The total mass is one, its first moment is $A$, and its visible lower edge is $1-\gamma$. For $0\le q_0\le\pi$, integrating $S_r$ from $-q_0$ to $q_0$ yields
\[
 \nu_r([0,\lambda(q_0)])=
 \frac{2}{\pi}\arctan\!\left(\frac{1+r}{1-r}\tan(q_0/2)\right).
\]
The unique half-mass angle therefore has $\tan(q_{1/2}/2)=t$ and $\cos q_{1/2}=\gamma$. It follows that
\begin{equation}
 E_{1/2}=1-\gamma^2=A^2,\qquad F_r=A .
 \label{eq:median}
\end{equation}
The fixed-band signal and the mean both vanish linearly in $1-r$; the median vanishes quadratically. At every finite $r<1$ these are inelastic fluctuations. Projecting out a ground multiplet \emph{after} starting at $r=1$ would be a different experiment. Figure~\ref{fig:ising} compares the cumulative law and its scales.
\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/ising-quantile.pdf}
\caption{The exact infinite-chain Ising benchmark (energies in units of the flip rate). A: at $r=0.8$, the cumulative local mass reaches one-half at $E_{1/2}=F_r^2$. Only the supported energy interval is drawn. B: the band signal for $0.5<|q|<1.5$ and the normalized mean vanish linearly in $1-r$, whereas the median vanishes quadratically. All curves evaluate the formulas in the text; there is no finite-size extrapolation.}\label{fig:ising}
\end{figure}

\section{A finite-range obstruction to a linear first moment}\label{sec:east}
\begin{theorem}\label{th:no}
For each fixed band $U=\{q:a<|q|<b\}$ with $0<a<b<\pi$, there is a sequence of finite open chains with on-site dimension four, $R=2$, $s=3$, incident strength $J\le6$, $\norm{n_x}\le2$, and unique ground state. Each $\Var(n_x)\ge1$. Along the sequence $\ee\to0$ and $F/\ee\to\infty$. In particular no constant depending only on these resources, the band, and a fixed positive lower variance bound implies $F\le C J\ee$ for the general class.
\end{theorem}

\begin{lemma}[A weakly occupied endpoint]\label{lem:east}
For a block of $n\ge2$ spins put $t_i=\ket1_i\langle1|_i$ and
\[
 H_{n,g}=\sum_{i=1}^n t_i-gX_1-g\sum_{i=2}^n t_{i-1}X_i .
\]
Let $w=\Var(t_n)$ and $e=\br{\delta t_n(H_{n,g}-E_{n,g})\delta t_n}$ in its ground state. For fixed $n$ and $g\downarrow0$, this state is unique,
\[
 w=\frac{g^{2n}}{(n!)^2}[1+o(1)],\qquad e/w\longrightarrow n .
\]
\end{lemma}
\begin{proof}
The unperturbed number operator has isolated simple ground vector $\ket{0\ldots0}$. In finite dimension the spectral projection and a vacuum-normalized ground vector are analytic near $g=0$, and the gap persists for sufficiently small $g$ at fixed $n$. Write $u_z$ for the ground amplitude of bit string $z$, $u_0=1$, and $|z|$ for its Hamming weight. For $z\ne0$ the eigenvalue equation is
\[
 (|z|-E_{n,g})u_z = g\sum_{z'\leftrightarrow z}u_{z'} .
\]
An edge flips bit one unconditionally or bit $i>1$ when its left neighbor is occupied. The recursion, or the convergent inverse on the nonvacuum block at small $g$, shows that no term before the graph distance from $0$ enters $u_z$. At the first nonzero order it is a sum of shortest paths with one inverse unperturbed weight per visited nonvacuum vertex. On a path reaching bit $n$ for the first time, bits $1,\ldots,n$ must previously have been switched on in that order, allowing the final activation of $n$. At exactly $n$ steps no bit can have been switched off. The only such path visits the successive prefix strings and ends at $\ket{1\ldots1}$ with amplitude $g^n/n!+O_n(g^{n+1})$. All other endpoint-occupied amplitudes are $O_n(g^{n+1})$. Normalization tends to one.

It follows that $p=\br{t_n}\sim g^{2n}/(n!)^2$ and $w=p(1-p)\sim p$. The vector $t_n\ket{0_g}/\sqrt p$ converges to $\ket{1\ldots1}$, where $\ket{0_g}$ denotes the normalized perturbed ground state. As $H_{n,g}-E_{n,g}$ converges in norm to $\sum_i t_i$, its Rayleigh quotient converges to $n$. Centering $t_n$ leaves the energy numerator unchanged since the ground state is annihilated by the shifted Hamiltonian. Hence $e/w\to n$. This argument uses no expansion uniform in $n$. Related factorial occupation tails for the quantum East model are analyzed in Ref.~\cite[App.~B]{pancotti}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:no}]
Choose $0<g_n\le1$ small enough that the lemma gives a unique block ground state, $w_n>0$ and $e_n/w_n\ge n/2$. On each site put one Ising spin and one auxiliary spin. For a chain of length $M$ divisible by $n$, take the sum of $H_{\rm I}(r,M)$ on the Ising layer and one $H_{n,g_n}$ on each disjoint auxiliary block. In the unique product ground state measure
\[
 n_x=Z_x^{\rm I}+\ind_{\{x\ {\rm is\ a\ right\ block\ endpoint}\}}\, t_x^{\rm aux}.
\]
At most three heat-bath terms touch a site, each of norm one. Auxiliary incident strength is at most $1+2g_n\le3$. All terms and probes thus obey the announced uniform bounds. Cross-layer centered correlations vanish. Excitations created by different layers or by different auxiliary blocks are orthogonal and their cross energy matrix elements vanish, since the Hamiltonian is a sum on tensor factors. The connected endpoint correlation is purely diagonal in the block index, giving exact identities
\begin{align}
 v&=1+w_n/n,\qquad \Var(n_x)=1+\ind_{\{x\ {\rm endpoint}\}}w_n,\nonumber\\
 \ee&=\av_U S_{r,M}+w_n/n,\qquad F=F_{r,M}+e_n/n .
 \label{eq:decomp}
\end{align}
By \eqref{eq:epsr}, choose a finite $r_n<1$ sufficiently close to one that $\ee_{r_n}\le w_n/(2n)$. By \eqref{eq:open} choose a finite multiple $M_n$ of $n$ for which $4/(M_nd_a^2)\le w_n/(2n)$. Then
\[
 0<\ee\le2w_n/n,\qquad F\ge e_n/n,\qquad F/\ee\ge e_n/(2w_n)\ge n/4.
\]
As $w_n$ is a projection variance it is at most $1/4$, which also proves $\ee\to0$.
\end{proof}
The high-energy component need carry only a vanishing fraction of the variance. The example allows a growing auxiliary period and a site-dependent probe, and it may require very long chains. It proves neither sharpness of the logarithmic correction in Theorem~\ref{th:bell} nor failure of a linear bound on $E_{1/2}$. A hard energy cutoff for individual local excitations is likewise not needed for any upper bound here.

\section{Controls and scope}
As a finite-volume control, use the open eight-spin chiral chain with $n_i=Z_i$, field $.43X+.27Z$, and nearest-neighbor bonds $X\otimes X+.71Y\otimes Y+.31Z\otimes Z+.13(X\otimes Y-Y\otimes X)$. This example lacks reflection symmetry. On $.25<|q|<1.2$, diagonalization gives $\ee\simeq0.400$, $v\simeq0.994$, $F\simeq4.08$ and $\Delta\simeq0.266$. Taking $s=2$ and summing absolute Pauli coefficients incident on one interior site gives $J=0.43+0.27+2(1+0.71+0.31+2\cdot0.13)=5.26$. At $p=3$ the upper bound on $B(\ee)/v$ is about $59.31$ (below $59.4$), without optimizing over odd orders. The control tests the commutator identity, Fourier support and interpolation, not saturation. For degree eight on $(-\pi/3,\pi/3)$ the norming matrix has least eigenvalue $5.57\times10^{-9}$ to three significant figures: a positive $\kappa$ can still give poor conditioning.

For the auxiliary example we use a vacuum-normalized eigenvector recurrence at $110$-digit precision. The following entries at $g=0.02$ display the rare variance and its conditional energy. The last column uses \eqref{eq:decomp} and the finite-volume upper bound on the band average, not a diagonalization of the composite chain.
\begin{center}\small
\begin{tabular}{rrrr}\toprule
Block length & Endpoint variance $w_n$ & $e_n/w_n$ & $F/\ee$ lower bound$^{*}$\\\midrule
2 & $4.00\times10^{-8}$ & 1.999 & 1.991\\
4 & $4.46\times10^{-17}$ & 3.993 & 3.978\\
8 & $4.15\times10^{-37}$ & 7.965 & 7.935\\\bottomrule
\end{tabular}\\[3pt]\footnotesize $^{*}$Rounded down for display; values taken from numerical endpoint evaluations.
\end{center}
For these examples choose $a=0.5$, $b=1.5$, write $\eta=w_n/(100n)$ and $c=0.12241743810962724<1-\cos(0.5)$ (a conservative decimal bound). Set $1-r=\eta c/16$ and take the first multiple of $n$ strictly larger than $16/(\eta c)$. Then $r\ge1/2$, $d_a^2\ge c$, and $\av_U S_{r,M}\le2(1-r)/c+4/(Mc)<\eta$. Thus $e_n/(n\ee_{\rm up})$ with $\ee_{\rm up}=w_n/n+2(1-r)/c+4/(Mc)$ is the estimate in the last column. The analytic proof of divergence uses Lemma~\ref{lem:east}, not finite arithmetic or fixed-$g$ extrapolation. Figure~\ref{fig:endpoint} shows all seven block lengths at this coupling. Separately, the exact Ising formulas at $1-r=10^{-3}$ give $\ee_r\simeq0.00284431$, $F_r\simeq0.00100050$ and $E_{1/2}\simeq1.00100\times10^{-6}$ on this same band.
\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/rare-endpoint.pdf}
\caption{Rare endpoint fluctuations at $g=0.02$. A: high-precision endpoint variances of a single block for $n=2,\ldots,8$. B: finite-volume lower estimates $e_n/(n\ee_{\rm up})$ for the composite ratio $F/\ee$ under the parameter choices in the text. These are not direct spectra of the composite chains, a claim of divergence at fixed $g$, or a test of their medians.}\label{fig:endpoint}
\end{figure}

All general results concern finite-range bounded interactions, genuinely on-site probes, and the intrinsic connected structure factor. Projected probes, optical form factors or long-range interactions do not automatically preserve the short Fourier support underlying \eqref{eq:transfer}. On a periodic finite grid one would need a norming constant for its actual sampled momenta. The optimal physical half-mass scaling and the obstruction at fixed unit cell with a uniform probe remain open.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}